\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[textwidth=153mm,textheight=232mm,centering,headsep=15pt]{geometry}
\usepackage{color}
\definecolor{refblue}{rgb}{.08,.21,.34}
\usepackage[colorlinks=true,linkcolor=black,citecolor=refblue,urlcolor=refblue]{hyperref}
\hypersetup{pdftitle={The sharp dimension-independent Euclidean Steiner ratio},
  pdfauthor={Ilia Bardamov},pdflang={en},
  pdfsubject={Metric geometry and geometric optimization},
  pdfkeywords={Steiner ratio, Steiner tree, minimum spanning tree,
               regular simplex, graph Laplacian, Lean 4}}
\def\LeanReleaseURL{https://github.com/lIlab171/steiner-preprints/releases/tag/lean-v1.0.0}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\T}{\mathsf T}
\DeclareMathOperator{\tr}{tr}

\newcommand{\EE}{\mathcal E}
\newcommand{\ind}[1]{\one_{\{#1\}}}
\newcommand{\code}[1]{\texttt{#1}}
\title[The dimension-independent Euclidean Steiner ratio]
  {The sharp dimension-independent\\ Euclidean Steiner ratio}
\author{Ilia Bardamov}
\date{15 December 2026 (first posted on
\href{https://github.com/lIlab171/steiner-preprints/releases/tag/v1.0.0}{GitHub}),
revised 26 December 2026}

\begin{document}
\begin{abstract}
Let $M$ be the length of a minimum spanning tree on $n\ge 2$ points in
Euclidean space, and let $S$ be the infimum of the lengths of networks
connecting them with additional vertices allowed. We prove that
$S\ge CM+(1-C)|e|$ for every edge $e$ of every minimum spanning tree,
where $C=\sqrt{3}/(4-\sqrt{2})$. The inequality is strict for $n\ge 3$.
Consequently $S/M\ge C+(1-C)/(n-1)$. As the dimension and the number of
points vary, the infimum of $S/M$ is exactly $C$ and is never attained.
This matches the asymptotic upper bound of Chung and Gilbert.
The proof uses one system of leaf forces at all distance thresholds.
At each threshold the connected components color the leaves of a tree.
A trace inequality reduces the estimate to one leaf per color.
The main results are formalized in Lean 4.
\end{abstract}
\maketitle

\section{The bound and its scope}\label{sec:intro}

How much can one save by adding junctions to a shortest tree on a set of
terminals? Let $P=\{p_1,\ldots,p_n\}\subset\R^d$ have $n\ge2$ distinct
points, $d\ge1$. Write $M=M(P)$ for the length of a minimum spanning
tree on $P$. A network is a finite graph with straight edges connecting
$P$, with extra vertices allowed anywhere in $\R^d$. Write $S=S(P)$
for the infimum of the sums of edge lengths of such networks. The
Steiner ratio of $P$ is $S/M$. Put
\[
 C=\frac{\sqrt3}{4-\sqrt2}=0.669835\ldots,\qquad
 \rho=\frac1{\sqrt2},\qquad
 \delta=\left(C-\frac12\right)(1-\rho)>0 .
\]

\begin{theorem}\label{thm:main}
For every edge $e$ of every minimum spanning tree on $P$,
\begin{equation}\label{eq:edge}
 S\ge CM+(1-C)|e|.
\end{equation}
There is equality for two terminals, and strict inequality for $n\ge3$.
More precisely, let $a$ and $b$ be the largest and second largest edge
lengths of the tree, counted with multiplicity, with $b=0$ for $n=2$.
Then
\begin{equation}\label{eq:extra}
 S\ge CM+(1-C)a+\delta b .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:sharp}
For every such $P$,
\begin{equation}\label{eq:size}
 \frac{S(P)}{M(P)}\ge C+\frac{1-C}{n-1}>C.
\end{equation}
The dimension-independent Euclidean Steiner ratio is
\begin{equation}\label{eq:exact}
 \inf_{\substack{d\ge1,\ P\subset\R^d\\ 2\le |P|<\infty}}
 \frac{S(P)}{M(P)}=C.
\end{equation}
No finite configuration attains this infimum.
\end{corollary}

Indeed, $M>0$ and $a\ge M/(n-1)$, so \eqref{eq:size} follows at once
from \eqref{eq:edge}. For the reverse inequality in \eqref{eq:exact},
Section~\ref{sec:sharp} gives explicit networks on regular simplices
with $2^m$ vertices. Only an upper bound on their lengths is needed.

\subsection*{Context}
Chung and Gilbert \cite[p.~314]{CG} constructed trees on regular
simplices giving the asymptotic upper bound
$\sqrt{3/2}/(2^{3/2}-1)=C$. For the lower bound, Du, Wu, Lu and
Xu \cite{DWLX} report a Steiner ratio greater than $0.62$ in each
Euclidean dimension $d\ge2$. See also \cite[p.~9]{FGK}.
Theorem~\ref{thm:main} matches the asymptotic construction and gives
a correction depending on the spanning tree.

In a preprint dated 23 December 2026, Eriksson~\cite[Theorem~1]{Eri}
obtains the same infimum~\eqref{eq:exact} by a different argument
using a quadratic energy and single-linkage distances.

Both $d$ and $n$ vary in \eqref{eq:exact}. The infimum for a fixed
$d$ \cite[Question~2.4]{Tep} and the optimal topology of a Steiner
tree on a given simplex are separate problems.

\subsection*{Idea of the proof}
At a distance threshold $t$, join all pairs of terminals at distance at
most $t$. Let $k(t)$ count the resulting components. The integral of
$k(t)-1$ is $M$. We seek a comparable quantity whose integral is a lower
bound on the length of \emph{every} competing network.

Extract a tree from the network and assign unit forces to its leaves.
At each threshold, color the leaves by their components and add the
forces of each color. Place the colors at mutual distance one so that
the work is proportional to the trace of a matrix square root.
Deleting a leaf of a repeated color cannot increase the trace.
With one leaf per color, a choice of axes gives the desired bound
in terms of $k(t)$. The estimates add because every placement uses
the \emph{same} original leaf forces.

\section{From a network to a fixed system of forces}\label{sec:work}

\subsection{Network conventions}
For clarity, a network may be recorded as a finite set of ordered pairs
of points. A pair may be traversed in either direction. A loop costs
zero, and if both orientations of a segment occur, both lengths enter
the cost. Connectivity is by paths through endpoints. Subdivision
allows a crossing to be used as a junction whenever desired. Discarding
loops and redundant orientations preserves connectivity and never
increases the cost.

Call a network \emph{internal} if all endpoints lie in $P$. There are
only finitely many internal networks, and the complete graph connects
$P$. A minimum-cost internal network, after removal of loops, is a
spanning tree. Indeed, any redundant orientation or cycle edge joining
distinct points could be removed at a positive saving. Conversely, any
spanning tree can be recorded with one orientation per edge. Thus the
minimum internal cost is $M$, and $M>0$. A loop satisfies \eqref{eq:edge} as soon as any
positive-length edge does.

A \emph{full tree} will mean an abstract tree whose leaves are the
terminals, each occurring once, and whose other vertices all have
degree three. A realization assigns a point to every vertex, with
$p_i$ assigned to leaf $i$. Distinct vertices may coincide. The
length of a realization counts each abstract edge once.

\begin{lemma}\label{lem:trim}
The infimum of the lengths of realizations of full trees is $S$.
\end{lemma}
\begin{proof}
Keep the connected component containing the terminals and take a
spanning tree of that component. Prune nonterminal leaves and replace
each path through a nonterminal vertex of degree two by the edge
between its neighbors. The triangle inequality bounds the new length
by the old one. Repeat until neither operation applies.

At each terminal of degree at least two, attach a new leaf at the same
point and transfer the terminal label to it. The old vertex now has
degree at least three. At a vertex of degree $r\ge4$, move two incident
branches to a new vertex at the same point and join the two vertices by
an edge of length zero. Their degrees are $r-1$ and $3$. Repeating this
operation gives a full tree at no extra cost. For $n=2$ it is a single
edge.

Conversely, identify vertices at the same point in any realization,
orient each edge once and discard duplicate ordered pairs. Each path
between terminals still gives a walk after omitting stationary steps.
This gives a network of at most the original length.
\end{proof}

\subsection{Leaf forces}
Fix one full tree $T$. Cut any edge, called the central edge, and
direct the branches on both sides away from the cut. Give the two
sides opposite unit vectors $u$ and $-u$ in an auxiliary Euclidean
space $H$. At every fork split the incoming vector $g$ into
\begin{equation}\label{eq:split}
 g_U=\tfrac12g+\tfrac{\sqrt3}{2}t,\qquad
 g_V=\tfrac12g-\tfrac{\sqrt3}{2}t,
\end{equation}
where $t$ is a new unit vector. Take $u$ and the axes $t$ at all
forks to be mutually orthogonal. There are $n-2$ forks by the degree
sum formula, so $H=\R^n$ suffices. Let $f_i$ be the vector arriving
at leaf $i$.

All these vectors have norm one, and the two children sum to their
parent. Hence $\sum_i f_i=0$, and the sum over the leaves on either
side of any edge has norm one. For distinct leaves,
\begin{equation}\label{eq:gram}
 \ip{f_i}{f_j}=-2^{1-d_T(i,j)},
\end{equation}
where $d_T(i,j)$ counts edges on the path, including edges of length
zero. Indeed, two departing vectors at a fork have inner product
$-1/2$, and each subsequent step along either branch halves the inner
product. For leaves on opposite sides of the cut we start with $-1$
across the central edge. Thus the Gram matrix is independent of the
cut and the axes. The same path weights occur in balanced minimum
evolution \cite[eq.~(1)]{FJ}.

\subsection{A bound on work}
For positions $y_i\in H$ call $\sum_i\ip{f_i}{y_i}$ the work of the
leaf forces. We give the finite extension argument behind the work
bound, a form of Kirszbraun's theorem \cite[pp.~77--78]{Kir}.

\begin{lemma}\label{lem:work}
Suppose that $\norm{y_i-y_j}\le\norm{p_i-p_j}$ for all $i,j$. For
every realization of $T$ of length $L$,
\begin{equation}\label{eq:work}
 \sum_i\ip{f_i}{y_i}\le L .
\end{equation}
\end{lemma}
\begin{proof}
First extend the assignment $p_i\mapsto y_i$ by one more point $x$.
Write $r_i=\norm{p_i-x}$. On the simplex of weights $w_i\ge0$,
$\sum_i w_i=1$, put $\bar y=\sum_i w_i y_i$ and
$\bar p=\sum_i w_i p_i$. Consider
\[
 \Phi(w)=\sum_i w_i\big(\norm{y_i}^2-r_i^2\big)-\norm{\bar y}^2.
\]
Expanding squared differences gives
\begin{align*}
 \Phi(w)
 &=\tfrac12\sum_{i,j}w_iw_j\norm{y_i-y_j}^2-\sum_i w_i r_i^2\\
 &\le\tfrac12\sum_{i,j}w_iw_j\norm{p_i-p_j}^2-\sum_i w_i r_i^2
 =-\norm{\bar p-x}^2\le0 .
\end{align*}
Take a maximizer, which exists by compactness. For each coordinate
vector $e_i$, the right derivative at $s=0$ satisfies
\[
 0\ge \left.\frac{d}{ds}\Phi\big((1-s)w+s e_i\big)\right|_{s=0^+}
   =\norm{y_i-\bar y}^2-r_i^2-\Phi(w).
\]
Thus $x\mapsto\bar y$ preserves the distance inequalities. Iteration
extends the map to every distinct vertex position in the realization.
Coincident points have the same image.

Denote these images by $Y_v$. Root $T$ at any vertex and write $I_v$
for the leaves below the directed edge $av$ from parent $a$ to child
$v$. Expanding each $y_i$ along its path from the root, the root term
vanishes because the total force is zero. We obtain
\begin{equation}\label{eq:telwork}
 \sum_i\ip{f_i}{y_i}
 =\sum_{av}\left\langle\sum_{i\in I_v} f_i,Y_v-Y_a\right\rangle
 \le\sum_{av}\norm{Y_v-Y_a}\le L .
\end{equation}
The first inequality uses the unit norm of every cut sum.
\end{proof}

\section{The work of a coloring}\label{sec:color}

Give each leaf a color $c(i)\in\{1,\ldots,k\}$, using every color,
where $k\ge2$. Let $G$ be the matrix whose rows are the color forces
\[
 G_a=\sum_{i:\,c(i)=a} f_i,\qquad K=GG^\T .
\]
The rows of $K$ sum to zero. By \eqref{eq:gram}, for $a\ne b$,
\[
 -K_{ab}=\sum_{i:\,c(i)=a}\ \sum_{j:\,c(j)=b}2^{1-d_T(i,j)}>0 .
\]
Thus $K$ is the Laplacian of a complete graph with positive edge
weights. For any such Laplacian $L$ and any real vector $h$,
\begin{equation}\label{eq:dirichlet}
 h^\T Lh=\sum_{a<b}(-L_{ab})(h_a-h_b)^2 .
\end{equation}
In particular $L$ is positive definite on $\one^\perp$, where
$\one$ is the all-ones vector. Set
\[
 B=\sqrt K,\qquad R=B^{-1}\ \text{on }\one^\perp,\qquad R\one=0,
 \qquad \EE(K)=\rho\tr B .
\]
Here and below matrix square roots are positive semidefinite.

\begin{lemma}\label{lem:root}
The matrix $B$ is itself a complete graph Laplacian with positive
weights.
\end{lemma}
\begin{proof}
Put $\gamma=1+\max_a K_{aa}$ and $W=I-K/\gamma$. The matrix $W$ is
symmetric and entrywise nonnegative, with row sums one. Define
\[
 X_0=0,\qquad X_{r+1}=\tfrac12(W+X_r^2).
\]
All $X_r$ are symmetric and entrywise nonnegative. They increase
entrywise since multiplication by nonnegative matrices preserves
entrywise inequalities. Their row sums are at most one by induction.
The entrywise limit $X$ therefore exists and satisfies $2X=W+X^2$.
It follows that $D=\sqrt\gamma\,(I-X)$ satisfies $D^2=K$.
Symmetry gives $\norm{D\one}^2=\one^\T K\one=0$. Also $X\ge W/2$
entrywise, so $D$ has strictly negative off-diagonal entries.
By \eqref{eq:dirichlet}, $D$ is positive semidefinite, hence $D=B$.
\end{proof}

\begin{proposition}\label{prop:maximum}
The maximum of $\sum_a\ip{G_a}{Y_a}$ over positions $Y_a\in H$ of
diameter at most one is $\EE(K)$. It is attained at the rows of
\begin{equation}\label{eq:positions}
 Z=\rho RG .
\end{equation}
These rows have pairwise distance one.
\end{proposition}
\begin{proof}
Let $\Pi=I-\one\one^\T/k$. Since the columns of $G$ belong to
$\one^\perp$ and $BR=RB=\Pi$, we have
\[
 ZZ^\T=\tfrac12 RKR=\tfrac12\Pi,\qquad BZ=\rho G .
\]
The first identity gives $\norm{Z_a-Z_b}=1$ for $a\ne b$. Using the
second identity and summing by unordered pairs gives
\begin{align*}
 \rho\sum_a\ip{G_a}{Y_a}
 &=\sum_{a<b}(-B_{ab})\ip{Z_a-Z_b}{Y_a-Y_b}\\
 &\le\sum_{a<b}(-B_{ab})=\tfrac12\tr B .
\end{align*}
Each inner product is at most one by Cauchy--Schwarz, and the
weights are positive by Lemma~\ref{lem:root}. Taking $Y=Z$ gives
equality. Division by $\rho$ yields $\EE(K)$ since $1/(2\rho)=\rho$.
\end{proof}

The value of the maximum depends only on $K$. Thus we may estimate
it using any realization of the color forces with that Gram matrix.
When we combine different colorings, \eqref{eq:positions} will always
be applied to the forces fixed in Section~\ref{sec:work}.

\section{Deleting a leaf of a repeated color}\label{sec:delete}

Suppose two or more leaves have color $x$. Delete one of them, say
$\ell$, and suppress its now bivalent neighbor $o$ by joining the
two remaining branches $U,V$ with one edge. The new tree is full and
still has all $k$ colors. Let $K'$ be its color Gram matrix, computed
afresh by \eqref{eq:gram}. In particular the forces on the remaining
leaves may change.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{.93pt}
\begin{picture}(320,80)
 \put(2,3){\line(1,0){48}}
 \put(2,3){\line(2,3){24}}
 \put(50,3){\line(-2,3){24}}
 \put(80,3){\line(1,0){48}}
 \put(80,3){\line(2,3){24}}
 \put(128,3){\line(-2,3){24}}
 \put(26,39){\line(3,1){39}}
 \put(104,39){\line(-3,1){39}}
 \put(65,52){\circle*{3.5}}
 \put(65,52){\line(0,1){21}}
 \put(65,73){\circle*{4}}
 \put(72,73){\makebox(0,0)[l]{$\ell$ of color $x$}}
 \put(65,41){\makebox(0,0){$o$}}
 \put(26,15){\makebox(0,0){$U$}}
 \put(104,15){\makebox(0,0){$V$}}
 \put(159,39){\makebox(0,0){$\longrightarrow$}}
 \put(192,3){\line(1,0){48}}
 \put(192,3){\line(2,3){24}}
 \put(240,3){\line(-2,3){24}}
 \put(270,3){\line(1,0){48}}
 \put(270,3){\line(2,3){24}}
 \put(318,3){\line(-2,3){24}}
 \put(216,39){\line(1,0){78}}
 \put(216,15){\makebox(0,0){$U$}}
 \put(294,15){\makebox(0,0){$V$}}
\end{picture}
\caption{Every path from $U$ to $V$ loses one edge. The paths
within either branch are unchanged.}\label{fig:delete}
\end{figure}

\begin{lemma}\label{lem:delete}
In this operation $\EE(K')\le\EE(K)$.
\end{lemma}
\begin{proof}
For leaves $i$ in $U$ and $j$ in $V$, put
\[
 \alpha_i=2^{1-d_T(o,i)},\qquad \beta_j=2^{1-d_T(o,j)} .
\]
Each family sums to one. Indeed, start with mass one at the first
vertex of the branch and halve the mass at each fork. By \eqref{eq:gram}, the weights of $\ell i$ and $\ell j$ were
$\alpha_i/2$ and $\beta_j/2$. The weight of $ij$ doubles from
$\alpha_i\beta_j/2$ to $\alpha_i\beta_j$ since its path loses one
edge (Figure~\ref{fig:delete}).

Write $L_{ab}=(e_a-e_b)(e_a-e_b)^\T$ in color coordinates. A pair
of leaves of colors $a,b$ and weight $w$ contributes $wL_{ab}$ to
$K$, including zero when $a=b$. Distributing the lost weights over
pairs of leaves in opposite branches gives
\begin{equation}\label{eq:change}
 K-K'=\tfrac12\sum_{i\in U,\,j\in V}\alpha_i\beta_j
 \big(L_{x,c(i)}+L_{x,c(j)}-L_{c(i),c(j)}\big).
\end{equation}
Multiplying by $R$ from Section~\ref{sec:color}, taking traces and
polarizing, we obtain
\begin{equation}\label{eq:polar}
 \tr\big(R(K-K')\big)=
 \sum_{i\in U,\,j\in V}\alpha_i\beta_j
 (e_x-e_{c(i)})^\T R(e_x-e_{c(j)}) .
\end{equation}

Each mixed product on the right is nonnegative. To see this, fix
$v=c(j)$. If $v=x$ the product vanishes. Otherwise
$h=R(e_x-e_v)$ satisfies $Bh=e_x-e_v$. At any maximum coordinate
$a$ of $h$ we have
\[
 (Bh)_a=\sum_{b\ne a}(-B_{ab})(h_a-h_b)>0 ,
\]
because $h$ is nonconstant and all the weights are positive by
Lemma~\ref{lem:root}. Only $x$ has positive right-hand side.
The mixed product is $h_x-h_{c(i)}\ge0$.

Finally set $D=\sqrt{K'}$. Both $B$ and $D$ annihilate constants.
Using $BR=RB=\Pi$ and cyclicity of trace, we get
\begin{align*}
 0&\le\tr\big((B-D)R(B-D)\big)\\
  &=\tr B-2\tr D+\tr(RK')\\
  &\le 2\tr B-2\tr D ,
\end{align*}
since $R$ is positive semidefinite and \eqref{eq:polar} gives
$\tr(RK')\le\tr(RK)=\tr B$. This comparison requires no commutation
of $B$ with $D$.
\end{proof}

Repeated application gives a full tree with just one leaf of each
color. Any choice of surviving representatives suffices. The deletion
inequality can be an equality, for instance when one entire branch
has color $x$. In this case \eqref{eq:change} gives $K=K'$.

\section{One leaf per color}\label{sec:axes}

\begin{proposition}\label{prop:level}
For every full tree with $k\ge2$ nonempty colors,
\begin{equation}\label{eq:level}
 \EE(K)\ge C(k-1)+(1-C)+\delta\ind{k\ge3}.
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:delete} it suffices to consider $k$ leaves with
distinct colors. Identify the leaves with the coordinates of $\R^k$.
We construct a system of forces for which the work at the positions
$\rho e_i$ can be computed explicitly. These positions have mutual
distance one, so Proposition~\ref{prop:maximum} bounds their work
from above by $\EE(K)$.

Cut an edge into sides $A,B$ and orient both sides away from the cut.
For each branch $D$ define vectors $w_D,\mu_D$ and a number $q_D$.
At a leaf $i$ set $w_i=\mu_i=e_i$ and $q_i=1$. At a fork with
children $U,V$ put
\begin{equation}\label{eq:axes}
 \begin{aligned}
 w_D&=\rho(w_U+w_V),& t_D&=\rho(w_U-w_V),\\
 \mu_D&=\tfrac12(\mu_U+\mu_V),& q_D&=\tfrac{\rho}{2}(q_U+q_V).
 \end{aligned}
\end{equation}
The vector $w_D$ and the axes $t$ of all forks in $D$ form an
orthonormal basis of the coordinate subspace on $D$. Indeed, in
the union of the child bases the pair $w_U,w_V$ is replaced by
the orthonormal pair $w_D,t_D$. Disjoint supports also give
$\ip{w_D}{\mu_D}=q_D$ by induction.

Start with $u=\rho(w_A-w_B)$ on $A$ and $-u$ on $B$. This is a
unit axis orthogonal to all the fork axes. Use \eqref{eq:split}
at $D$ with $t=t_D$ and the plus sign for $U$. By \eqref{eq:gram}
the leaf forces so constructed have exactly the required Gram matrix.

An incoming vector $g$ on a branch $D$ contributes
$\rho\ip{g}{\mu_D}$ to the work of its leaves if we count only the
part inherited from $g$. This follows by induction since each child
inherits $g/2$. The contribution from the two starting vectors is
\[
 \rho\ip{u}{\mu_A-\mu_B}=\tfrac12(q_A+q_B).
\]
At each fork $D$, the two new transverse terms together contribute
\begin{equation}\label{eq:fork}
 \frac{\sqrt3\,\rho}{2}\ip{t_D}{\mu_U-\mu_V}
 =\frac{\sqrt3}{4}(q_U+q_V)
 =C(q_U+q_V-q_D).
\end{equation}
The last equality uses $C(1-\rho/2)=\sqrt3/4$, which explains the
constant in the theorem.

Summing \eqref{eq:fork} within each side gives $C$ times the sum of
its leaf values minus $C$ times its root value. This also holds for
a side consisting of one leaf, where the difference is zero.
Each leaf has $q_i=1$, so the total work is
\begin{equation}\label{eq:value}
 C(k-q_A-q_B)+\tfrac12(q_A+q_B)
 =Ck-(C-\tfrac12)(q_A+q_B).
\end{equation}
By \eqref{eq:axes}, all $q_D\le1$ and every nonleaf has $q_D\le\rho$.
Thus $q_A+q_B\le2$, with the stronger bound $1+\rho$ for $k\ge3$.
Substitution in \eqref{eq:value} proves \eqref{eq:level}.
\end{proof}

\subsection*{Two and three colors after deletion}
With two distinct leaves the forces are opposite, so the eigenvalues
of $K$ are $0,2$ and the work is exactly $1$. With three distinct
leaves every path between two leaves has two edges. Thus $K$ has
diagonal $1$ and off-diagonal entries $-1/2$. The two nonzero
eigenvalues are both $3/2$, giving $\EE(K)=\sqrt3$. In particular
the surplus in \eqref{eq:level} arises already for three colors,
without needing any deletion to be strict.

\section{Combining the distance thresholds}\label{sec:combine}

For $t\ge0$, form the graph on $P$ of all pairs at distance at most
$t$. Write $k(t)$ for its number of connected components. These are
the components obtained after processing a whole distance level in
Kruskal's algorithm \cite[Construction~A]{Kru}.

\begin{lemma}\label{lem:mst}
For any minimum spanning tree $F$ on $P$ and every $t\ge0$,
\[
 k(t)-1=\#\{e\in F:|e|>t\}.
\]
\end{lemma}
\begin{proof}
If $\norm{p_i-p_j}\le t$ and the tree path between them contains an
edge longer than $t$, removing that edge and adding $p_ip_j$ strictly
shortens the tree. Thus every edge of the threshold graph has its two
endpoints connected in the forest of edges of $F$ of length at most
$t$. Conversely the forest is a subgraph of the threshold graph. Their
components therefore agree. Cutting $r$ edges of a tree leaves $r+1$
components.
\end{proof}

Consequently, with $a,b$ as in Theorem~\ref{thm:main},
\begin{equation}\label{eq:layers}
 \int_0^\infty (k(t)-1)\,dt=M,\qquad
 \int_0^\infty \ind{k(t)\ge2}\,dt=a,\qquad
 \int_0^\infty \ind{k(t)\ge3}\,dt=b .
\end{equation}
Indeed, an edge of length $r$ is counted on $[0,r)$. At least two
edges are counted exactly for $t<b$, including when $a=b$. This
convention handles ties and also gives zero for the last integral
when $n=2$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take any connecting network and form a full tree $T$ of no greater
length by Lemma~\ref{lem:trim}. Fix the leaf forces $f_i$ of this tree
once and for all. Color the leaves by the $k(t)$ components, writing
$c_t(i)$ for the color of leaf $i$. If $k(t)\ge2$, sum the fixed
forces by color to obtain $G(t)$, put $K(t)=G(t)G(t)^\T$ and choose
$Z(t)$ by \eqref{eq:positions}. Define
\[
 z_i(t)=Z_{c_t(i)}(t)\quad\text{if } k(t)\ge2,\qquad
 z_i(t)=0\quad\text{if } k(t)=1.
\]
The auxiliary trees used for deletion and the axes used in
Section~\ref{sec:axes} enter only in estimating the scalar
$\EE(K(t))$. Every $z_i(t)$ lies in the same space $H$ as the
original $f_i$.

Take the positions $y_i=\int_0^\infty z_i(t)\,dt$. All the integrals
here are finite sums over intervals between successive distinct
distances, starting at zero. Indeed the coloring is constant on each
such interval and all $z_i$ vanish beyond the diameter. Two terminals
at distance $r$ are in the same component for $t\ge r$. Therefore
\[
 \norm{y_i-y_j}
 \le\int_0^\infty\norm{z_i(t)-z_j(t)}\,dt
 \le\int_0^\infty\ind{t<\norm{p_i-p_j}}\,dt=\norm{p_i-p_j}.
\]
By Lemma~\ref{lem:work} the network length is at least
\begin{align*}
 \sum_i\ip{f_i}{y_i}
 &=\int_{\{t\ge0:\,k(t)\ge2\}}\EE(K(t))\,dt\\
 &\ge \int_0^\infty
 \big[C(k(t)-1)+(1-C)\ind{k(t)\ge2}+\delta\ind{k(t)\ge3}\big]\,dt\\
 &=CM+(1-C)a+\delta b .
\end{align*}
The equality on the first line uses Proposition~\ref{prop:maximum},
the inequality uses Proposition~\ref{prop:level}, and the last line
uses \eqref{eq:layers}.

By Lemma~\ref{lem:mst}, $M,a,b$ depend only on the terminals.
Taking the infimum over the competing networks therefore proves
\eqref{eq:extra}. Since
$0<C<1$ and $a\ge |e|$, this gives \eqref{eq:edge}. For $n\ge3$
the common surplus $\delta b$ is positive. For $n=2$ the direct
segment has length $M=a$, giving equality.
\end{proof}

\section{Sharpness on regular simplices}\label{sec:sharp}

Here is a direct construction for the upper bound of Chung and
Gilbert \cite[p.~314]{CG}. For a related doubling construction see
Fleischmann et al.\ \cite[Theorem~9 and Proposition~1]{FGKMP}.
Their Proposition~1 identifies the limit of the ratios for the
constructed trees provided it exists. We compute lengths explicitly
for a sequence with a balanced binary tree.

\begin{proposition}\label{prop:upper}
For $n=2^m$, $m\ge2$, let $P_n=\{\rho e_i:1\le i\le n\}\subset\R^n$.
Then
\begin{equation}\label{eq:simplex}
 M(P_n)=n-1,\qquad S(P_n)\le Cn-(2C-1)\sqrt{2/n}.
\end{equation}
\end{proposition}
\begin{proof}
The pairwise distances are one, so every spanning tree has length
$n-1$. Split the labels into two equal
halves $A,B$ and keep splitting each part equally down to singletons.
Join the roots of the halves by the central edge. Use the axes of
\eqref{eq:axes} and the vectors of \eqref{eq:split}, starting with
$g_A=u=\rho(w_A-w_B)$ and $g_B=-u$.

For any branch $D$ with $s$ labels, equal splitting gives
$w_D=\one_D/\sqrt s$ and $q_D=1/\sqrt s$, where $\one_D$ is its
coordinate indicator. Let $b_D$ be the barycenter of the points
$\rho e_i$ with $i\in D$. Place the vertex of $D$ at
\begin{equation}\label{eq:coords}
 X_D=b_D-\lambda_s g_D,\qquad
 \lambda_1=0,\qquad \lambda_s=1/\sqrt{6s}\quad(s\ge2).
\end{equation}
The leaves are at the prescribed points. If $U,V$ are the children
of $D$, then
\[
 b_U-b_D=\frac{t_D}{\sqrt{2s}},\qquad
 b_V-b_D=-\frac{t_D}{\sqrt{2s}}.
\]
Since $1/\sqrt{2s}=\sqrt3\,\lambda_s$, we have
\begin{align*}
 X_U-X_D
 &=\lambda_s(g_D+\sqrt3\,t_D)-\lambda_{s/2}g_U
  =(2\lambda_s-\lambda_{s/2})g_U .
\end{align*}
The analogous formula holds for $V$. For $s=2$ the coefficient equals
$2\lambda_2>0$. For $s\ge4$ it equals $(2-\sqrt2)\lambda_s>0$.
On the central edge we have $b_A-b_B=\sqrt{2/n}\,u$, so
\[
 X_A-X_B=\left(\sqrt{2/n}-2/\sqrt{3n}\right)u ,
\]
again with positive coefficient.

Thus every edge displacement is a positive multiple of the unit
force sum on its forward side. This remains true on reversing
orientation, since both the displacement and the force sum change
sign. Substituting $Y_D=X_D$ in \eqref{eq:telwork} shows that the
length of this realization is exactly the work at its leaves.
Using \eqref{eq:value} with $q_A=q_B=\sqrt{2/n}$ gives
$Cn-(2C-1)\sqrt{2/n}$. Passing to a network can only decrease the
length, which proves \eqref{eq:simplex}.
\end{proof}

For example, at $n=4$ the four pendant edges have length $1/\sqrt3$
each. The central edge has length $1/\sqrt2-1/\sqrt3$. Their sum
is $\sqrt3+1/\sqrt2$, in agreement with \eqref{eq:simplex}.

\begin{proof}[Completion of the proof of Corollary~\ref{cor:sharp}]
For the displayed sequence of simplices we have
\[
 C<\frac{S(P_n)}{M(P_n)}
 \le C+\frac{C-(2C-1)\sqrt{2/n}}{n-1}
 \le C+\frac{C}{n-1}.
\]
The right-hand side tends to $C$ as $m\to\infty$. This proves
\eqref{eq:exact}, and \eqref{eq:size} rules out attainment.
The argument requires only the exhibited networks, without any
optimality assumption on their topology.
\end{proof}

\clearpage
\section{Formal verification}\label{sec:lean}

The Lean~4 definitions in \code{CG/Spec.lean} use the ordered-pair
convention of Section~\ref{sec:work}. The table lists the main results.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\hline
\textit{Lean theorem} & \textit{Conclusion}\\
\hline
\code{CG.lower} & $M>0$ and $CM\le S$\\
\code{CG.strong} & An internal optimum exists. Every such optimum obeys \eqref{eq:edge}\\
\code{CG.two\_points} & $M=S=\norm{p_1-p_2}$ for two terminals\\
\code{CG.strict\_strong} & Strict inequality in \eqref{eq:edge} for $n\ge3$\\
\code{CG.ratio\_gap} & The lower bound $S/M\ge C+(1-C)/(n-1)$\\
\code{CG.dyadic\_simplex} & The explicit network bound \eqref{eq:simplex}\\
\code{CG.sharp} & Examples with $S/M<C+\varepsilon$ for every $\varepsilon>0$\\
\code{CG.exact} & $C$ is the greatest lower bound in \eqref{eq:exact}\\
\code{CG.not\_attained} & No finite configuration realizes $C$\\
\hline
\end{tabular}
\end{center}

In particular, \code{CG/Strict.lean} obtains strictness by a uniform
positive correction. Its lemma \code{CG.MST.third} and
\code{CG.network\_bound\_extra} give the correction in \eqref{eq:extra}
by choosing two longest edges of a Kruskal tree when $n\ge3$.
Lemma~\ref{lem:mst} shows that the ordered list of lengths is the
same for every minimum spanning tree.

In the lower bound, Lean keeps the original square root and
potentials fixed through successive
deletions and estimates the resulting quadratic form. It also proves
the single-deletion trace comparison separately. For the upper bound,
Lean uses induction on paired midpoints to construct a network within
the same cost bound. The coordinate calculation in
Section~\ref{sec:sharp} gives a direct geometric proof.

With Lean~4.19.0 and mathlib v4.19.0, the only axioms reported for
\code{CG.lower}, \code{CG.strong}, \code{CG.sharp} and \code{CG.exact}
are \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The proofs were replayed in a fresh environment using the same Lean
kernel. This checks the formal statements. Independent review of the
manuscript remains separate.

\subsection*{Formalization archive}
\href{\LeanReleaseURL}{\code{ChungGilbert-Lean-4.19.0.zip}}, v1.0.0, SHA-256
\begin{center}
\small\code{2873f6f4bd99062e7f2cc43ebbb549ad5dc38bcb3d42ea8c04b431e69a3727f8}
\end{center}
\subsection*{Use of AI}
OpenAI Codex developed the mathematical argument, wrote the Lean
formalization and verification scripts, and drafted the manuscript.
I have not yet personally checked the proof or its formalization.

\end{document}